\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.1in,vmargin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={An Effective Zero-Free Region for GL(3) x GL(3) Rankin-Selberg L-Functions},pdfauthor={Sayed Barez},
 pdfsubject={Exceptional zeros of Rankin-Selberg L-functions}}
\newtheorem{thm}{Theorem}
\newtheorem{prop}{Proposition}[section]
\newtheorem{lem}[prop]{Lemma}

\theoremstyle{remark}

\newcommand{\Q}{\mathbb Q}

\newcommand{\R}{\mathbb R}
\newcommand{\A}{\mathbb A}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\X}{\mathcal X}
\newcommand{\BC}{\mathrm{BC}}
\newcommand{\AI}{\mathrm{AI}}
\newcommand{\eone}{\mathbf 1}

\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\re}{Re}
\DeclareMathOperator{\im}{Im}
\DeclareMathOperator{\Gal}{Gal}
\title{An Effective Zero-Free Region for\\[2pt]$\GL_3\times\GL_3$ Rankin--Selberg $L$-Functions}
\author{Sayed Barez}
\date{}

\begin{document}
\maketitle
\begin{abstract}
Let $\pi$ and $\sigma$ be unitary cuspidal automorphic representations of $\mathrm{GL}_3$ over a number field $F$. We prove a logarithmic zero-free region for their Rankin--Selberg $L$-function after removing the Hecke factors indexed by characters $\xi$ such that $\sigma\simeq\pi^\vee\otimes\xi$. The constant is effective and depends only on $[F:\mathbb Q]$. The argument uses the adjoint lift to $\mathrm{GL}_8$ obtained through triality. We construct nonnegative logarithmic coefficients for a cusp paired with its own twist and for a pair with distinct cuspidal adjoints. A bounded sequence of quadratic base changes reduces the remaining cases to cyclic cubic induction and adjoints of type $3+5$. No automorphic tensor product on $\mathrm{GL}_9$ is required.
\end{abstract}

\section{Introduction}

Let $F$ be a number field of degree $d$ and let $\pi,\sigma$ be
unitary cuspidal automorphic representations of $\GL_3(\A_F)$.
Use the unitary normalization and write $L$ for the product over
all finite places. Put
\begin{equation}\label{eq:characters}
 \X(\pi,\sigma)=
   \{\xi\text{ a unitary Hecke character of }F:
                      \sigma\simeq\pi^\vee\otimes\xi\}.
\end{equation}
This set is empty or a coset of the finite self-twist group of
$\pi$. Define the meromorphic quotient
\begin{equation}\label{eq:quotient}
              D_{\pi,\sigma}(s)=
       \frac{L(s,\pi\times\sigma)}
            {\displaystyle\prod_{\xi\in\X(\pi,\sigma)}L(s,\xi)} ,
\end{equation}
with removable singularities filled in.

\begin{thm}\label{th:main}
There exists an effectively computable constant $c_d>0$, depending
only on $d$, such that $D_{\pi,\sigma}(s)$ is holomorphic and
nonzero for
\begin{equation}\label{eq:region}
      \re s\ \ge\ 1-\frac{c_d}
               {\log\!\bigl(C(\pi)C(\sigma)(3+|\im s|)^{9d}\bigr)} .
\end{equation}
Here $C$ is the analytic conductor including the field discriminant.
\end{thm}

In particular, if $\sigma$ is outside the twist class of
$\pi^\vee$, the numerator itself has this zero-free region.
For example, when $\sigma=\pi^\vee$ and $\pi$ has no nontrivial
self-twist, the denominator in \eqref{eq:quotient} is exactly
$\zeta_F(s)$. The theorem makes no zero-free assertion about the
Hecke factors that have been removed.

Thorner \cite[Theorem~1.2]{thorner} treats products of twisted
symmetric squares of two cuspidal representations of $\GL_2$.
Further families are studied by Thorner and Zhao \cite{tz}.
We treat arbitrary unitary cuspidal inputs on $\GL_3$, including
pairs for which both adjoints are cuspidal and neither input is
essentially self-dual. We impose no algebraicity or temperedness
assumption.

\subsection*{Method}

The main automorphic input is the forward adjoint transfer from
$\GL_3$ to $\GL_8$ via triality. This supplies standard, Rankin--Selberg
and square factors whose logarithmic coefficients can be expressed
in terms of the two original Satake traces. We choose positive
weights on these factors so that the resulting real logarithmic
coefficients are nonnegative at every good prime power. The weight
of a prospective target zero must exceed the combined contribution
of the poles. The strict differences in the three principal
calculations are
\[
       \begin{array}{lc}
         \text{Twist of a cuspidal adjoint}&1\\
         \text{A cusp paired with its own twist}&1/8\\
         \text{Distinct cuspidal adjoints without self-twists}&1/18 .
       \end{array}
\]
In the third case a shift by an imaginary power of the norm
can create two additional poles. We use a shifted copy of the
target zero to offset them.

Section~\ref{sec:reduction} controls the number and discriminants
of the fields introduced to reach these cases. We count the
multiplicities in the adjoint after base change, including when
a cuspidal constituent splits. Throughout, isobaric decompositions
are taken with multiplicities.

\section{Automorphic inputs and conductors}\label{sec:input}

Write $A=\Ad\pi$, $B=\Ad\sigma$, and abbreviate a twist
$\tau\otimes\chi$ by $\tau\chi$. We specify the results on
adjoints used in the proof.

\begin{enumerate}
\item Gan, Shin and Takanashi \cite[Corollary~3.11]{gst} construct
the adjoint lift as a unitary isobaric sum on $\GL_8$.
Takanashi \cite[Theorem~B]{tak} identifies the local parameters at
all places and shows that two such lifts agree precisely when the
inputs differ by a twist or a contragredient twist. In particular,
for every unitary $\xi$,
\begin{equation}\label{eq:exact}
      L(s,\pi\times(\pi^\vee\xi))=L(s,\xi)L(s,A\xi).
\end{equation}
This is an identity of the full finite products, by the local
decomposition of the endomorphism representation into its scalar
line and traceless part.

\item We use Gan's classification \cite[Theorem~1.3]{gan} for the
composite triality lift, as constructed in \cite{gst,tak}.
The adjoint is self-dual with trivial central character.
A character occurs precisely in the cyclic cubic induction case.
There the degrees are $1+1+3+3$ or eight ones. Outside this
case its constituents are distinct self-dual orthogonal cusps.
If a degree-two block occurs, the possible degrees are $2+6$,
$2+3+3$ and $2+2+2+2$. The other possibilities are $3+5$,
$4+4$ and a cuspidal adjoint. In type $4+4$ both central
characters are nontrivial quadratic characters.

\item In type $3+5$ there is a determinant-one self-dual twist
$X$ of $\pi$ and a unitary cuspidal representation $\tau$ of
$\GL_2(\A_F)$ such that
\begin{equation}\label{eq:35}
      A=X\boxplus W,\qquad
      X=\Sym^2\tau\otimes\omega_\tau^{-1},\qquad
      W=\Sym^4\tau\otimes\omega_\tau^{-2}.
\end{equation}
See \cite[Theorem~9.2]{gan} and \cite[Lemmas~5.5--5.6]{tak}.
Cuspidality of both blocks excludes the solvable polyhedral cases
for $\tau$. Twisting $\tau$ to be unitary does not change either
normalized power.
\end{enumerate}

\subsection{The character factors}

By \eqref{eq:exact} a character $\nu$ in $\eone\boxplus A$
occurs with multiplicity equal to the pole order at one of
$L(s,\pi\times(\pi^\vee\nu^{-1}))$. Indeed after twisting this
list by $\nu^{-1}$, only trivial characters give poles there, and
the other standard factors are nonzero at one. The simple-pole
criterion for a cuspidal Rankin product says this multiplicity
is one if $\pi\nu\simeq\pi$ and zero otherwise. Each nontrivial
self-twist has order three by comparison of determinants.
Consequently, when \eqref{eq:characters} contains $\xi$, the
quotient in \eqref{eq:quotient} equals the standard product of
the constituents of $A\xi$ of degree greater than one. In
particular it is holomorphic, with the empty product interpreted
as one. If \eqref{eq:characters} is empty, no character twist
of the Rankin product has a pole.

\subsection{Conductor conventions}

For a unitary cusp $\tau$ on $\GL_n$ over a number field $K$,
write its archimedean factor as a product of real gamma factors
$\Gamma_\R(s+\mu_j)$, splitting complex factors into two real
ones. We can take
\[
 C(\tau)=|D_K|^n\,\mathrm N\mathfrak f_\tau
                 \prod_{j=1}^{n[K:\Q]}(3+|\mu_j|),
\]
where $D_K$ is the discriminant and $\mathfrak f_\tau$ the finite
conductor. We use multiplicativity on isobaric sums. Equivalent
conventions change our logarithmic bounds by effective constants
depending on the degree and ranks. We use the Rankin conductor
bounds of \cite[(2.8)]{tz}, in particular
\begin{equation}\label{eq:conduct}
       C(\tau_1\times\tau_2)
       \ll C(\tau_1)^{n_2} C(\tau_2)^{n_1},
        \qquad n_i=\deg\tau_i .
\end{equation}
All implied constants below are effective, with ranks bounded
absolutely and field degrees bounded in terms of $d$.

The local identity underlying \eqref{eq:exact} gives
$C(A)\ll C(\pi)^6$, and similarly for $B$. A character occurring
as a direct summand of a local parameter at every place has
conductor bounded by that of the parameter. In particular the
twist $\xi$ in \eqref{eq:exact} has conductor bounded by that of
$\pi\times\sigma$. If $\sigma=\pi\chi$, apply this observation to
$\pi^\vee\times\sigma$ to bound $C(\chi)$. Central characters
are also controlled. On every ramification group the codimension
of invariants in the determinant is at most that for the original
representation, and the archimedean determinant parameters are
bounded by the corresponding sums of absolute parameters.

Let $s=\beta+it$. Replacing $\sigma$ by $\sigma|\det|^{it}$
translates both the numerator and all character factors of
\eqref{eq:quotient} by $it$. Since
\[
      C(\sigma|\det|^{it})\le C(\sigma)(3+|t|)^{3d},
\]
it suffices to work at real $\beta$ with the shifted pair, now
denoted again by $\pi,\sigma$. Put $Q=C(\pi)C(\sigma)$ for this
pair. It will suffice to keep every auxiliary conductor bounded
by a fixed power of $Q$ with exponent depending only on $d$.
For any character $\chi$ we write $\chi=\eta|\cdot|^{iu}$ with
$\eta$ trivial on the positive real subgroup of the id\`ele
class group. The normalized imaginary shift $|u|$ is bounded by a
fixed power of $C(\chi)$ by the archimedean parameters.

\section{Logarithmic derivatives with omitted Euler factors}\label{sec:analytic}

In each comparison use a common finite set $\mathcal S$ containing
the archimedean places, all ramification, the different and all
places over two. We can include all places above the corresponding
rational primes, as in the rational-place convention of
Finis--Lapid \cite{fl}. This enlarges the sum of the log norms
by at most a degree factor. Write $L^{\mathcal S}$ for omission
of these places. When working over an auxiliary field the same
convention applies there.

We use standard factors, Rankin products of unitary cusps, and
the partial functions
\begin{equation}\label{eq:squares}
             f(s)=L^{\mathcal S}(s,R,r\otimes\xi),
                   \qquad r=\Sym^2\ \text{or}\ \wedge^2 ,
\end{equation}
where $R$ is a unitary cusp and $\xi$ a unitary character. A
unitary cusp can be written $R=R_0|\det|^{ia}$ with normalized
central character trivial on the positive real axis. For
$\xi=\xi_0|\cdot|^{ib}$ put $w=2a+b$ in \eqref{eq:squares}.
For a standard or Rankin factor use the corresponding single
shift or sum of shifts. For an isobaric representation we apply
the estimates to its individual cuspidal factors.

\begin{lem}\label{lem:log}
Suppose the ranks are bounded and the field degree is bounded in
terms of $d$. Suppose also that the conductors of the inputs are
at most $Q^{O_d(1)}$ and
$\sum_{v\in\mathcal S_f}\log q_v\ll_d\log Q$.
Each factor $f$ just listed is nonzero and holomorphic for
$\re s>1$. Its only possible pole on $\re s=1$ is simple at
$1-iw$. Let $e=1$ if that pole occurs and $e=0$ otherwise.
For real $1<s<5/4$ and any submultiset $\mathcal Z$ of its zeros
in $|\rho-3|\le5/2$,
\begin{equation}\label{eq:log}
 -\re\frac{f'}{f}(s)
 \le e\,\frac{s-1}{(s-1)^2+w^2}
            -\sum_{\rho\in\mathcal Z}\re\frac1{s-\rho}
            +O_d(\log Q).
\end{equation}
For a square factor a pole at $1-iw$ requires
$R_0^\vee\simeq R_0\xi_0$.
\end{lem}

\begin{proof}
For standard and Rankin functions we use the analytic properties
in \cite[\S3]{ht} and \cite[\S2]{tz}. For \eqref{eq:squares} use
\cite[Theorem~5.1 and Lemma~5.2]{fl} on the normalized data
and translate by $iw$. In either case
\[
                  h(s)=(s+iw)(s-1+iw)^e f(s)
\]
is entire of finite order. Extra omissions multiply by exponential
polynomials. The two complementary square factors multiply to the
partial Rankin product of $R$ with $R\xi$. Neither square has a
pole to the right of one and their product is nonzero there.
On the line $\re s=1$ the complementary square cannot cancel a
pole by Shahidi's nonvanishing theorem \cite[Theorem~1.1]{sha}.
The Rankin pole criterion gives the stated necessity.

We give the growth argument to keep the dependence on the field
explicit. At finite places the local parameters of the two
twisted squares sum to the tensor parameter for $R\times(R\xi)$.
Their conductor exponents are nonnegative and sum to the Rankin
exponent \cite[\S5.1, pp.~30--31]{fl}. For bounds on absolute
values in the local functional equations one can use the
corresponding arithmetic gamma factors. The characteristic-zero
compatibility up to a root of unity is due to Henniart \cite{gamma}, as
explained in \cite[p.~20]{gl}. At infinity the gamma shifts form
submultisets of the Rankin shifts. The real parts of these shifts
are at least $-1$ and the finite Euler parameters have absolute
value at most $q_v$, using the local exponent bounds in
\cite[Proposition~3.3]{ms}. The same bounds hold for standard and
Rankin factors. The conductors of the bounded-rank products are
controlled by \eqref{eq:conduct}.

Absolute Euler estimates on $\re s\ge3$ give upper and lower
bounds for $|f(s)|$ there by degree constants. On $\re s=-2$
the functional equation has dual argument of real part three.
Conductor powers, including the discriminant, cost $Q^{O_d(1)}$.
At each omitted finite place the inverse Euler polynomials on
the left and the Euler factors on the dual line together cost
at most $q_v^{O(1)}$, apart from the conductor powers already
counted. At infinity Stirling's estimate gives a bound
$(Q(3+|\im s|))^{O_d(1)}$ for the gamma ratio. Indeed, after
conjugation the two real gamma arguments differ by five before
halving, and the numerator argument has real part at least two
before halving. Bounded imaginary parts are covered by continuity
of the reciprocal gamma function. The shifts $w$ are polynomially
bounded by the input conductors.

Apply Phragm\'en--Lindel\"of on $-2\le\re s\le6$ to $h(s)$
divided by a sufficiently large fixed power of $s+4$. Finite
order suffices here and no uniform constant from the finite-order
assertion is needed. We obtain
\[
                    |h(3)|\gg_d1,\qquad
                      \max_{|s-3|\le3}|h(s)|\le Q^{O_d(1)} .
\]
Jensen's formula bounds the number of zeros of $h$ in
$|s-3|\le5/2$ by $O_d(\log Q)$. Divide out their Blaschke factors
in the disk of radius three centered at three. The quotient has
the same boundary bound, modulus at the center at least $|h(3)|$,
and a holomorphic logarithm in the disk of radius $5/2$.
Borel--Carath\'eodory and Cauchy's estimate bound its logarithmic
derivative on the disk of radius two by $O_d(\log Q)$. Each
reflected term from the Blaschke factors is bounded there, so
\[
              \frac{h'}h(s)=\sum_{|\rho-3|\le5/2}\frac1{s-\rho}
                                         +O_d(\log Q)
\]
with zeros of $h$ counted with multiplicity. Their real parts are
at most one. Taking real parts, undoing the pole factors and
discarding unwanted zeros proves \eqref{eq:log}.
\end{proof}

\subsection{Positivity and a strict inequality}

At a good place $v$ and an integer $k\ge1$, a factor with Satake
matrix $g_v$ contributes $\tr(g_v^k)$ to the logarithmic coefficient
after removal of the common factor $\log q_v$. We take real parts
and form nonnegative rational linear combinations of these
coefficients. Equivalently one may clear the denominators of the
weights and take the corresponding product.

If all resulting coefficients are nonnegative, the weighted sum
of the real negative logarithmic derivatives is nonnegative at
each real $s>1$. Indeed, writing $H$ for the product after clearing
denominators, apply Landau's theorem to the Dirichlet series of
\[
             -\tfrac12\left(\frac{H'}H(s)+
                                   \overline{\frac{H'}H(\bar s)}\right).
\]
It converges absolutely sufficiently far to the right, has
nonnegative coefficients, and is holomorphic for $\re s>1$ by
Lemma~\ref{lem:log}. Hence its abscissa of convergence is at most
one.

If the total pole weight is at most $r$ and a real target zero
$\beta$ contributes weight $m>r$, we obtain, with $s=1+u$,
\begin{equation}\label{eq:gain}
                0\le\frac r u-\frac{m}{s-\beta}+K_d\log Q .
\end{equation}
For $\Delta=m-r>0$ choose $0<b\le1/16$ with
$bK_d<\Delta/4$, and put $u=b/\log Q$. If
$1-\beta\le u\Delta/(4m)$, then $mu/(s-\beta)\ge m-\Delta/4$.
Multiplication of \eqref{eq:gain} by $u$ gives a contradiction.
We may always shrink the region so that $\beta>56/65$.

For the complete finite functions a zero near one persists after
omitting Euler factors, since these omissions multiply by
polynomials in $q_v^{-s}$. In passing a zero to another field we
will also use the converse direction. For a pair of unitary
ternary cusps all local Rankin exponents are bounded above by
$2(1/2-1/10)=4/5$ by \cite[Proposition~3.3]{ms}. Thus no omitted
inverse Euler polynomial vanishes in $\re s>56/65$. The corresponding
standard factors of unitary cusps have exponent less than $1/2$.

\section{Trace formulas and quadratic base change}\label{sec:reduction}

\subsection{Traces at prime powers}

At an unramified place let $a,b$ be the traces of the $k$th
powers of the two ternary parameters, $d_1,d_2$ their determinants.
Put
\[
     x=|a|,\quad y=|b|,\quad T=x^2-1,\quad V=y^2-1,\quad
                           r=a^3/d_1 .
\]
The determinants have modulus one. The inverse eigenvalue multiset
equals the conjugate multiset by local unitarity, so $T,V$ are
the traces of the corresponding powers for $A,B$. If $S,U$ denote
the traces for the symmetric and exterior squares of $A$, then
\begin{equation}\label{eq:trace}
  U=1-3x^2+2\re r,\qquad
  S=x^4+x^2-2\re r,\qquad S+U=T^2 .
\end{equation}
Indeed a matrix $g$ with trace $a$ and determinant $d_1$ here
satisfies $\tr(g^2)=a^2-2d_1\bar a$ by the Newton identities.
The trace of $\Ad(g)^2$ is $|\tr(g^2)|^2-1$, giving
\eqref{eq:trace} by addition and subtraction. In particular
\begin{equation}\label{eq:S}
                        S\ge x^2(x-1)^2\ge0 .
\end{equation}
These formulas hold for every $k$, without a bound on $x$.

\subsection{Eliminating quadratic self-twists}

For a unitary isobaric list $A=\boxplus_i m_i A_i$ with distinct
cuspidal constituents put $\langle A,A\rangle=\sum_i m_i^2$,
and extend the pairing bilinearly on lists. In degree eight its
value on a nonempty list lies between one and $64$.

\begin{lem}\label{lem:quad}
Suppose $A\delta\simeq A$ for a nontrivial quadratic character
$\delta$ cutting out $E/F$. Then the ternary base changes
$\pi_E,\sigma_E$ are cuspidal and
\begin{align}
 \langle\Ad\pi_E,\Ad\pi_E\rangle&=2\langle A,A\rangle,\notag\\
 \langle\Ad\sigma_E,\Ad\sigma_E\rangle
             &=\langle B,B\rangle+\langle B,B\delta\rangle .
                                                        \label{eq:norm}
\end{align}
If $\X(\pi,\sigma)=\varnothing$, then
$\X(\pi_E,\sigma_E)=\varnothing$, and every real zero of
$L(s,\pi\times\sigma)$ in $(56/65,1)$ persists upstairs.
The conductors and the new discriminant are bounded by fixed powers
of $Q$ depending only on $d$.
\end{lem}
\begin{proof}
Use cyclic base change and automorphic induction
\cite[Chapter~III]{ac}, with local compatibility as in \cite{hen}.
A quadratic self-twist of a ternary cusp is impossible by comparison
of determinants, so the two base changes remain cuspidal. At good
places the adjoint commutes with restriction. Isobaric uniqueness
therefore identifies $\Ad\pi_E$ with $\BC_{E/F}A$, and similarly
for $\sigma$. The partial Rankin product of the upstairs list with
its dual factors into the downstairs product and its $\delta$
twist. Comparing pole orders at one gives \eqref{eq:norm} by Rankin
nonvanishing on the line.

If $\sigma_E\simeq\pi_E^\vee\lambda$ and $c$ generates
$\Gal(E/F)$, then $u=\lambda^c/\lambda$ is a self-twist of
$\pi_E^\vee$, with $u^3=1$ and $u^c=u^{-1}$. The character
$\lambda u^2$ gives the same twist and is invariant since its
conjugate divided by itself is $u^{1-4}=1$. It descends to $F$.
The cyclic fiber theorem then makes $\sigma$ a contragredient
twist of $\pi$, a contradiction. At common good places,
\[
 L_E^{\mathcal S_E}(s,\pi_E\times\sigma_E)
      =L_F^{\mathcal S}(s,\pi\times\sigma)
                        L_F^{\mathcal S}(s,\pi\times(\sigma\delta)).
\]
Both factors on the right are holomorphic by the same exclusion.
The local bounds following \eqref{eq:gain} justify restoring the
omitted finite factors on the left.

For the conductor assertion take a constituent $D$ of $A$.
Both $D$ and $D\delta$ occur. The scalar line in the local
endomorphism parameter of $D$ shows that $\delta$ is everywhere
a summand of the parameter of $D^\vee\times(D\delta)$.
Thus $C(\delta)$ is bounded by a fixed power of $C(A)$ by
\eqref{eq:conduct}. The conductor-discriminant formula controls
$|D_E|$. More generally, for a cyclic extension $E/F$ of degree
two or three, the local induction identity
\[
         L_E(s,\pi_E)=\prod_{\lambda\in\widehat{\Gal(E/F)}}
                                              L_F(s,\pi\lambda)
\]
holds also with the completed factors. The local conductor formula
for induction identifies the discriminant-weighted finite part
upstairs with the product of those downstairs, and the archimedean
gamma parameters combine as multisets. Equation~\eqref{eq:conduct}
therefore bounds the new conductors. The same reasoning applies to
an extension cut out by a cubic self-twist of a ternary cusp.
\end{proof}

\begin{lem}\label{lem:stop}
Suppose a ternary cusp is not induced from a cyclic cubic extension.
Unless its adjoint has type $3+5$ or is cuspidal without nontrivial
self-twists, its adjoint has a nontrivial quadratic self-twist.
\end{lem}
\begin{proof}
A self-twist of a cuspidal degree-eight adjoint has order dividing
eight and hence gives a quadratic self-twist by taking a power.
In the reducible cases other than $3+5$, the classification in
Section~\ref{sec:input} gives an orthogonal constituent of degree
two or four with nontrivial quadratic central character $\delta$.
For degree two, trivial determinant would give symplectic type
because the exterior square is the determinant. For type $4+4$
the nontrivial determinants are part of the classification.

At an unramified place with $\delta_v(\varpi_v)=-1$ this constituent
has eigenvalue $-1$, since its multiset is invariant under inversion
and has product $-1$. The ternary roots must then include an
opposite pair. For roots $\alpha,-\alpha,\gamma$ the eight adjoint
roots are
\[
            1,1,-1,-1,\quad
                 \pm\alpha/\gamma,\quad\pm\gamma/\alpha .
\]
They are unchanged by multiplying by $-1$. At places where the
character is one there is nothing to check. Isobaric uniqueness
gives $A\delta=A$, as in \cite[Lemma~4.1]{tak}.
\end{proof}

For a pair with $\X=\varnothing$ stop if either cusp is cyclically
induced. Otherwise apply Lemma~\ref{lem:quad} to either side
permitted by Lemma~\ref{lem:stop}. The product of the two
multiplicity norms at least doubles at every step and is at most
$64^2$. Thus there are at most twelve quadratic steps. In
particular the degree is at most $2^{12}d$ before any final
cubic extension, and every logarithmic conductor cost is
$O_d(\log Q)$.

\section{Contragredient twists}\label{sec:adjoint}

We first handle every pair with $\X(\pi,\sigma)\ne\varnothing$.
By \eqref{eq:exact} we need an estimate for the noncharacter
constituents of a twisted adjoint.

\begin{prop}\label{pr:adj}
Let $\psi$ be a unitary character of $F$. Remove the degree-one
constituents from $A=\Ad\pi$ and call the remaining list $A^\circ$.
Then $L(\beta,A^\circ\psi)$ has no real zero for
\[
                  \beta\ge1-\frac{c_d'}{\log(C(\pi)C(\psi))}
\]
with $c_d'>0$ effective.
\end{prop}

\begin{proof}
We use the standard zero-free results recorded in
\cite[Proposition~1.1(1)--(3)]{tz}. At a real argument they exclude
exceptional zeros for a non-self-dual unitary cusp, a cusp of
degree two or three, and a cusp admitting a nontrivial self-twist.
In particular the last condition persists under arbitrary unitary
twists.

\smallskip
\noindent\emph{The cuspidal adjoint.}
Write $\psi=\eta|\cdot|^{iw}$ as in Section~\ref{sec:input}.
If $A\eta=A$, replace $\psi$ by $|\cdot|^{iw}$, leaving the
target unchanged. This replacement costs only a bounded factor
on the logarithmic conductor scale. We can now assume that either
$\eta=1$ or $A\eta\not\simeq A$.

At every good prime power let $T,U$ be as in \eqref{eq:trace} and
put $y=\re(\psi_v(\varpi_v)^k)$. We claim
\begin{equation}\label{eq:adjoint}
             128(1+T^2)+(257y+2)T+2(1+y)U>0 .
\end{equation}
The expression is affine in $y\in[-1,1]$. At $y=-1$ it is
$128(1-T)^2+T>0$ by the negative discriminant. At $y=1$ it is
bounded below by
\[
           1-9x^2-8x^3+128x^4
                 \ge1-13x^2+124x^4>0 .
\]
Here we used $|\re r|\le x^3$ and $2x^3\le x^2+x^4$.

Apply Lemma~\ref{lem:log} with weight $128$ each on $\zeta_F$
and $L(A\times A)$, weight $257$ on $L(A\psi)$, weight two
on $L(A)$, and weight two each on the exterior square of $A$
and its $\psi$ twist. In this and the following lists we suppress
the common argument and omission set. The logarithmic coefficient
is \eqref{eq:adjoint}. The untwisted exterior square is regular
at one since $A$ is orthogonal and its symmetric square has the
simple pole of the self Rankin product. The twisted exterior square
is either a translate of the untwisted one or has no pole on
$\re s=1$ by Lemma~\ref{lem:log}. Hence a real zero of the target
gives
\[
       \frac{257}{s-\beta}\le\frac{256}{s-1}
                              +O_d(\log(C(\pi)C(\psi))).
\]
The comparison \eqref{eq:gain} proves the assertion.

\smallskip
\noindent\emph{Characters and the type $3+5$.}
If $A$ has a character, every surviving constituent has degree
three by Section~\ref{sec:input}. In type $3+5$ write
$A=X\boxplus W$ as in \eqref{eq:35}. The degree-three constituent
is covered by the standard theorem. For $W\psi$ only the self-dual
case remains. In that case take
$\Pi=\eone\boxplus X\boxplus W\psi$. Its Rankin self-product
has pole order three at one and nonnegative logarithmic coefficients
at every good prime power. By \cite[Corollary~3.6]{tz},
\begin{equation}\label{eq:quintic}
               \frac{L(s,X\times(W\psi))}{L(s,W\psi)}
                         \quad\text{is holomorphic for }\re s>56/65 .
\end{equation}
Consequently a real zero in this interval has multiplicity at
least four in $L(s,\Pi\times\Pi)$, from the two standard and
the two cross factors. These zeros survive finite omission.
Apply \eqref{eq:gain} to the individual Rankin factors. Their
conductors are polynomial in $C(X)C(W)C(\psi)$ by
\eqref{eq:conduct}. In particular the argument requires no
estimate for the conductor of the binary representation in
\eqref{eq:35}.

\smallskip
\noindent\emph{Other reducible adjoints.}
Follow a constituent $D$ of degree at least two for which
$L(\beta,D\psi)$ vanishes. By Lemma~\ref{lem:stop} we have
$A\delta=A$ for some nontrivial quadratic $\delta$.
If $D\delta=D$, its twist is covered by the standard self-twist
theorem. Otherwise the quadratic base change $D_E$ is cuspidal
and the standard identity
\[
               L_E(s,D_E\psi_E)
                  =L_F(s,D\psi)L_F(s,D\psi\delta)
\]
carries the zero upstairs, because the factors downstairs are
entire. Here $\psi_E=\psi\circ\mathrm N_{E/F}$. The constituent
$D_E$ belongs to $\Ad\pi_E$. Its degree is unchanged and the
multiplicity norm of the adjoint doubles by \eqref{eq:norm}.
After at most six steps one of the cases already treated applies.
All estimates remain effective by Lemma~\ref{lem:quad}, including
the norm pullbacks of the character. This proves the proposition.
\end{proof}

For $\sigma=\pi^\vee\xi$ the character calculation following
\eqref{eq:exact} identifies $D_{\pi,\sigma}$ with
$L(s,A^\circ\xi)$. The conductor bound for $\xi$ now gives
Theorem~\ref{th:main} in this case. Henceforth assume
$\X(\pi,\sigma)=\varnothing$.

\section{Cyclic induction and a degree-five constituent}\label{sec:terminal}

By the reduction in Section~\ref{sec:reduction}, it is enough to
exclude a real zero in the stated region at the last field of
the quadratic tower. We use $F,\pi,\sigma$ for the data there,
retaining $Q$ as the original conductor scale.

\subsection{Cyclic cubic induction}

Suppose $\pi=\AI_{K/F}\lambda$ for a cyclic cubic field $K/F$.
Then, at common good places, the projection formula gives
\begin{equation}\label{eq:cubic}
             L_F^{\mathcal S}(s,\pi\times\sigma)
                   =L_K^{\mathcal S_K}(s,\lambda\otimes\sigma_K).
\end{equation}
If $\sigma_K$ is cuspidal, the standard degree-three zero-free
theorem applies by \cite[Proposition~1.1(2)]{tz}. Otherwise
$\sigma_K$ is the sum of the three conjugates $\mu_i$ of an
inducing character. No $\lambda\mu_i$ is invariant under
$\Gal(K/F)$. Such a product would descend to a character $\xi$
of $F$ and give $\sigma\simeq\pi^\vee\xi$, which is excluded.
Hence each $\lambda\mu_i$ induces a cuspidal degree-three
representation over $F$, to which the same standard theorem
applies.

The field $K$ is cut out by a cubic self-twist of $\pi$.
The estimates of Lemma~\ref{lem:quad} bound its discriminant and
the conductors of the base changes. The inducing characters are
constituents of those base changes and their conductors are bounded
individually by the direct sum identity. The conductor-discriminant
formula bounds the conductors after induction back to $F$.
Thus \eqref{eq:cubic} excludes a zero at the required scale.

\subsection{An adjoint of type \texorpdfstring{$3+5$}{3+5}}

Suppose $A$ has type $3+5$. By the stopping rule we may assume $B$
is either cuspidal or of type $3+5$. Normalize the first input by
a character so that it is the self-dual $X$ in \eqref{eq:35},
and transfer the inverse of that twist to the second input,
now denoted by $Y$. To check the conductor, write
$\pi^\vee=\pi\mu^{-1}$. Then $\mu$ is a scalar summand of the
local tensor square of $\pi$ and $\mu^3=\omega_\pi^2$. Thus
$\lambda_0=\omega_\pi\mu^{-1}$ satisfies
$\lambda_0^2=\mu$ and $\lambda_0^3=\omega_\pi$.
We take $X=\pi\lambda_0^{-1}$ and $Y=\sigma\lambda_0$.
Both conductors are polynomially controlled.

At a good prime power write $h,b,w,V$ for the traces of $X,Y,W,B$
respectively. Then $h$ is real, $h^2=1+h+w$, and $|b|^2=1+V$.
Adapting \cite[Lemma~3.2]{thorner} gives
\begin{equation}\label{eq:35pos}
 \begin{aligned}
  |2h+(1+h)b|^2
   &=4(1+h+w)+(2+3h+w)(1+V)\\
   &\quad+4\re\bigl((1+2h+w)b\bigr).
 \end{aligned}
\end{equation}
Interpret products of traces as Rankin factors and single traces
as standard factors. The constant terms give zeta weight six.
There is no degree-three constituent of $B$ equal to $X$, since
by \eqref{eq:35} that would make $Y$ a twist of $X$, contrary
to $\X=\varnothing$. A match with $W$ contributes at most one
additional pole. No other cross term can have a pole, by unequal
degrees or the exclusion of a contragredient twist. Here a pure
imaginary shift between self-dual blocks is necessarily trivial
by comparison of central characters. The target $X\times Y$
has weight eight, exceeding the total pole weight of at most seven.
Equation~\eqref{eq:gain} applies.

\section{A cusp paired with its own twist}\label{sec:own}

Suppose now that $A$ and $B$ are both cuspidal. If $A=B$,
Takanashi's fiber theorem \cite[Theorem~B]{tak} and
$\X=\varnothing$ imply $\sigma=\pi\chi$ for a unitary character
$\chi$. The conductor of $\chi$ is controlled by
Section~\ref{sec:input}. The Rankin product of the two adjoints
now has a pole, so we need a different positive expression.

At a good place and any power $k\ge1$ use the notation of
\eqref{eq:trace} and put $z=\chi_v(\varpi_v)^k$. Define
\[
       P=x^2+\re(a^2 z)=\tfrac12|\bar a+az|^2,\qquad
                    h=|\bar a+az|.
\]
Consider the coefficient
\begin{equation}\label{eq:own}
       \mathcal D=16P+S+\tfrac18 U+
                   \tfrac74\re\bigl((1+T)a d_1z^2\bigr)
                           +\tfrac98\re(a^2z).
\end{equation}

\begin{lem}\label{lem:own}
The coefficient \eqref{eq:own} is nonnegative at every good
prime power.
\end{lem}
\begin{proof}
Since $x^2a=\bar a a^2$ and $|d_1|=1$,
\[
      |x^2a d_1z^2-\bar r|
           =x\,|(az)^2-\bar a^2|\le 2x^2 h .
\]
The term $\tfrac74\re\bar r$ cancels the $r$-terms of $S+U/8$.
Using $\re(a^2z)\ge-x^2$ we obtain
\begin{align*}
     \mathcal D
       &\ge 8h^2+x^4-\tfrac12x^2+\tfrac18-\tfrac72 x^2 h\\
       &=8\left(h-\tfrac7{32}x^2\right)^2
                    +\tfrac{15}{128}x^4
                    +\tfrac12\left(x^2-\tfrac12\right)^2 .
\end{align*}
\end{proof}

Put $\rho=\pi\omega_\pi\chi^2$. The following table lists the
factors represented by \eqref{eq:own}. A weight in a row with
two factors applies to each factor, and the last column is the
combined pole weight of the row.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\hline
Partial factors & Weight & Pole weight\\
\hline
$\zeta_F,\ L(A)$                              & $16$ & $16$\\
$L(A,\Sym^2)$                                 & $1$ & $1$\\
$L(A,\wedge^2)$                               & $1/8$ & $0$\\
$L(\rho),\ L(A\times\rho)$                    & $7/4$ & $0$\\
$L(\pi\times(\pi\chi))$                      & $137/8$ & $0$\\
\hline
\end{tabular}
\end{center}
Orthogonality of $A$ puts the simple pole in the symmetric square
and leaves its exterior square regular. The degrees eight and
three exclude a pole of $L(A\times\rho)$. The last row has no
pole because $\X=\varnothing$. Hence the weight of a real target
zero exceeds the pole weight by $137/8-17=1/8$, as required.

\section{Distinct cuspidal adjoints}\label{sec:mixed}

Assume $A\ne B$ are cuspidal and neither has a nontrivial
self-twist. Put $\chi=\omega_\pi\omega_\sigma=\eta|\cdot|^{iw}$.
At each good prime power use the notation of \eqref{eq:trace},
put $z=d_1d_2$, $c=\re z$ and let $R$ be the symmetric-square
trace for $B$. Define
\begin{align}
 P_0&=\tfrac12\bigl(|ab+1|^2+|a+\bar b|^2\bigr)
                  =|a+\bar b|^2+TV/2,\label{eq:P}\\
 M&=(1+c)(S+R)+\re\{ab(3z+z^2+z^3/9)\},\notag\\
 G&=M+(2+1/18)\re(ab).\label{eq:G}
\end{align}

\begin{lem}\label{lem:mixed}
For $N=700000$ one has $NP_0+G\ge0$.
\end{lem}
\begin{proof}
At a zero of $P_0$ one has $x=y=1$ and $ab=-1$.
The two unit numbers $r=a^3/d_1$ and $h=b^3/d_2$ have product
$-\bar z$. Thus $\re(r+h)\le|1-\bar z|=\sqrt{2-2c}$.
With $l=\sqrt{2-2c}\in[0,2]$ we obtain
\begin{align*}
 (1+c)(S+R)&\ge (1+c)(4-2l)\\
           &=(1+c)(1+2c+(l-1)^2)\\
           &\ge(1+c)\bigl(1+2c+(1-2c)^2/9\bigr)\\
           &=2+1/9+3c+\re(z^2)+\re(z^3)/9 .
\end{align*}
Here $(l-1)^2=(1-2c)^2/(1+l)^2$. Substituting $ab=-1$ gives
$G\ge1/18$ on this zero set.

For the global estimate put $v=\sqrt{2P_0}$. Then
$|ab+1|,|x-y|,|xy-1|\le v$. When $v\le1/4$, both $x,y$ differ
from one by at most $2v$, since $\sqrt{xy}$ lies between them.
Replace $a,b$ by $a/x,b/y$ with determinants fixed. On $[1/2,3/2]$
the derivative of $t^4+t^2-2t^3\cos\theta$ has absolute value
at most $30$, so the change in $S+R$ is at most $120v$.
The normalized product differs from $-1$ by at most $2v$.
Now replace $b/y$ by $-\overline{a/x}$, changing $R$ by at most
$12v$ by the difference of cubes. The resulting pair has $P_0=0$.
The total change in $(1+c)(S+R)$ is at most $264v$. The terms
containing $ab$ change in total by at most $7v$, by comparison of
the initial product with $-1$. Consequently
\[
                  NP_0+G\ge Nv^2/2-271v+1/18>0
\]
since $N>9\cdot271^2$. For $v\ge1/4$, \eqref{eq:S} gives
$G\ge-7xy\ge-7(1+v)\ge-140v^2$, proving the lemma.
\end{proof}

\subsection{Poles and translated zeros}

The following partial factors realize the coefficient $NP_0+G$.
Each weight applies separately to each factor in its row.
\begin{center}
\begin{tabular}{@{}lc@{}}
\hline
Partial factors & Weight\\
\hline
$\zeta_F$ & $2N$\\
$L(A),\ L(B)$ & $N$\\
$L(A\times B)$ & $N/2$\\
$L(\pi\times\sigma)$ & $m=2N+2+1/18$\\
$L(A,\Sym^2),\ L(B,\Sym^2)$ & $1$\\
$L(A,\Sym^2\otimes\chi),\ L(B,\Sym^2\otimes\chi)$ & $1$\\
$L(\pi\times(\sigma\chi^j))$, $j=1,2,3$ & $3,\ 1,\ 1/9$ respectively\\
\hline
\end{tabular}
\end{center}
Indeed $|a+\bar b|^2=2+T+V+2\re(ab)$, which accounts for the
first four rows along with \eqref{eq:P} and \eqref{eq:G}.
No twist of the target has a pole. The product $A\times B$
has no pole either, since $A,B$ are distinct self-dual cusps
with trivial central characters. The untwisted symmetric squares
cost at most two poles in total. If $\eta\ne1$, neither twisted
square has a pole on the line by Lemma~\ref{lem:log} and the
absence of self-twists. We therefore have \eqref{eq:gain} with
$r=2N+2$ and $\Delta=1/18$.

Suppose $\eta=1$. Put $a_0=s-1$ and $b_0=s-\beta$ for a
putative real zero $\beta\in(56/65,1)$. The two additional
possible poles at $1-iw$ together contribute at most
$2a_0/(a_0^2+w^2)$. If $|w|\ge1$ this is bounded and can be
absorbed in the error. If $|w|<1$, the factor with $j=1$ in
the last row has a zero at $\beta-iw$ in the disk of
Lemma~\ref{lem:log}, since $(3-3/4)^2+1<(5/2)^2$.
This zero contributes with weight three. For
$1\le b_0/a_0\le3/2$ we have
\begin{equation}\label{eq:shift}
               \frac{3b_0}{b_0^2+w^2}
                         \ge\frac{2a_0}{a_0^2+w^2}.
\end{equation}
After clearing denominators the difference of the numerators is
$a_0b_0(3a_0-2b_0)+(3b_0-2a_0)w^2\ge0$. Thus the same pole
bound holds, including at $w=0$, where coinciding multiplicities
add. The choice following \eqref{eq:gain} ensures the required
ratio condition. This proves the zero-free estimate in the last
case.

\begin{proof}[Proof of Theorem~\ref{th:main}]
After the initial height shift, Proposition~\ref{pr:adj} treats
every contragredient twist. In the other cases the quadratic
reduction of Section~\ref{sec:reduction} preserves a real zero
and the exclusion of contragredient twists. Section~\ref{sec:terminal}
handles cyclic induction and type $3+5$. For two remaining cuspidal
adjoints, equality leads to Section~\ref{sec:own} and inequality
to Section~\ref{sec:mixed}. Each comparison has a fixed strict
gain, and \eqref{eq:shift} covers the possible translated poles.

There are at most twelve quadratic steps and at most one terminal
cubic extension. At every stage the inputs and the omitted
ramification have logarithmic cost $O_d(\log Q)$. All ranks,
weights and the number of factors are bounded absolutely.
Taking the minimum of the resulting effective constants after
these conductor comparisons gives a positive constant depending
only on $d$. Standard nonvanishing on and to the right of one
and the character cancellation in \eqref{eq:exact} finish the
proof after undoing the height shift.
\end{proof}


\begingroup
\small
\begin{thebibliography}{99}
\raggedright
\setlength{\itemsep}{3pt plus 1pt}

\bibitem{ac} J.~Arthur and L.~Clozel,
\emph{Simple Algebras, Base Change, and the Advanced Theory of the Trace Formula},
Annals of Mathematics Studies 120, Princeton University Press, 1989.

\bibitem{fl} T.~Finis and E.~Lapid,
\emph{On the analytic properties of intertwining operators I: global normalizing factors},
\href{https://arxiv.org/abs/1603.05475}{arXiv:1603.05475}.

\bibitem{gan} W.~T.~Gan,
\emph{Triality and adjoint lifting for $\GL(3)$},
\href{https://arxiv.org/abs/2512.08307}{arXiv:2512.08307}.

\bibitem{gst} W.~T.~Gan, S.~W.~Shin and Y.~Takanashi,
\emph{Twisted endoscopy and triality},
\href{https://arxiv.org/abs/2612.41383}{arXiv:2612.41383}.

\bibitem{gl} R.~Ganapathy and L.~Lomel\'i,
\emph{On twisted exterior and symmetric square $\gamma$-factors},
\href{https://arxiv.org/abs/1402.4056}{arXiv:1402.4056}.

\bibitem{ht} G.~Harcos and J.~Thorner,
\emph{A new zero-free region for Rankin--Selberg $L$-functions},
\href{https://arxiv.org/abs/2303.16889}{arXiv:2303.16889}.

\bibitem{gamma} G.~Henniart,
\href{https://doi.org/10.1093/imrn/rnp150}{\emph{Correspondance de Langlands et fonctions $L$ des carr\'es ext\'erieur et sym\'etrique}},
Int. Math. Res. Not. IMRN (2010), 633--673.

\bibitem{hen} G.~Henniart,
\href{https://www.numdam.org/article/BSMF_2012__140_1_1_0.pdf}{\emph{Induction automorphe globale pour les corps de nombres}},
Bull. Soc. Math. France \textbf{140} (2012), 1--17.

\bibitem{ms} W.~M\"uller and B.~Speh, with an appendix by E.~M.~Lapid,
\emph{On the absolute convergence of the spectral side of the Arthur trace formula for $\GL(n)$},
\href{https://arxiv.org/abs/math/0211030}{arXiv:math/0211030}.

\bibitem{sha} F.~Shahidi,
\href{https://msp.org/pjm/1997/181-3/pjm-v181-n3-p17-s.pdf}{\emph{On non-vanishing of twisted symmetric and exterior square $L$-functions for $\GL(n)$}},
Pacific J. Math. \textbf{181} (1997), no.~3, 311--322.

\bibitem{tak} Y.~Takanashi,
\emph{Twisted endoscopy for triality and adjoint lifting from $\GL_3$},
\href{https://arxiv.org/abs/2612.41393}{arXiv:2612.41393}.

\bibitem{thorner} J.~Thorner,
\emph{Exceptional zeros of $\GL_3\times\GL_3$ Rankin--Selberg $L$-functions},
\href{https://arxiv.org/abs/2508.09984}{arXiv:2508.09984}.

\bibitem{tz} J.~Thorner and S.~Zhao,
\emph{Landau--Siegel zeros of Rankin--Selberg $L$-functions},
\href{https://arxiv.org/abs/2601.04189}{arXiv:2601.04189}.
\end{thebibliography}
\endgroup
\end{document}